\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[letterpaper,left=.96in,right=.96in,top=0.91in,bottom=0.84in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{graphicx,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{slate}{HTML}{304B5D}
\definecolor{muted}{HTML}{516B77}
\newcommand{\platelabel}[1]{\textbf{#1}}
\makeatletter
\renewcommand{\@maketitle}{\newpage\null\vspace*{-2.6em}
  {\noindent\sffamily\small\bfseries\color{muted} MATHEMATICAL PHYSICS\par}
  \vspace{9pt}{\noindent\LARGE\bfseries\color{slate}\raggedright\@title\par}
  \vspace{10pt}{\noindent\normalsize Mark Gladden - Astra 6.2\par}
  \vspace{1.5pt}{\noindent\small EQP.ai research laboratory\par}
  \vspace{11pt}{\color{muted}\hrule height .45pt}\vspace{4pt}}
\makeatother
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\small}
\apptocmd{\thebibliography}{\setlength{\itemsep}{1.5pt}}{}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A physical separation bound for Gaussian pair mixtures in conformal crossing},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Physical sampling bounds for conformal crossing at external dimension four},pdfkeywords={conformal crossing, generalized free fields, finite point functionals, signed mixtures},pdflang={en-US}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\mix}{\mathrm{pair}}
\newcommand{\X}{\mathcal X}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\C}{\mathbb C}
\newcommand{\bin}[2]{\binom{#1}{#2}}
\title{A physical separation bound for Gaussian pair mixtures in conformal crossing}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct positive sums of complete four-dimensional conformal blocks that are exponentially close on each smaller radial bidisk to an exactly crossing rational function, yet remain an algebraic distance from simultaneous positivity and crossing in a specified family. At external dimension four the comparison family consists of rational crossing data plus signed mixtures of Gaussian pair corrections, each a product of two generalized free correlators of complementary dimensions minus the common background. On a compact set of physical Euclidean configurations the uniform distance from the positive part of this family is at least \(1/(576N^2)\) for \(N\ge64\), and a positive rational comparison gives the matching order. The estimate holds for finitely many atoms, for finite signed Borel measures with positive direct-integral block expansions, and for the respective uniform closures. No common bound on total variation is imposed across \(N\). A functional on 21 physical samples annihilates every pair correction and recovers a rational coefficient whose sign is forced by the exact twist-four primary atom at large spin. The bounds persist with two low block coefficients fixed and an outer radial budget. We also treat fixed finite power templates and identify an obstruction to exact annihilation for Gaussian triple products. We do not bound the distance to the unrestricted real-spectrum crossing cone.
\end{abstract}

\section{An example and the distance problem}
Consider the product of two independent generalized free scalar fields of dimensions \(3/2\) and \(5/2\). Its reduced four-point function is \(W_{3/2}W_{5/2}\), where
\[
 W_a(u,v)=1+u^a+(u/v)^a .
\]
It has external dimension four and positive coefficients for entire unitary conformal families. So does the product of four independent ordinary free scalars, with correlator \(W_1^4\). The convex combination
\begin{equation}
 G_* = 2^{-10}W_1^4+(1-2^{-10})W_{3/2}W_{5/2}
 \label{eq:gstar}
\end{equation}
will matter because it defeats a test that works on the entire positive rational family. Five physical samples suffice to recover all five coefficients of a rational function in the model of Nikolov, Rehren and Todorov (NRT). Their large-spin inequality gives \(\alpha_1\ge0\) for every positive rational correlator in this family \cite[Eqs.~(3.2)--(3.4)]{NRT}. Applied to \(G_*\) after subtracting the fixed background \(W_4\), the same five-point prescription gives about \(-0.083\). The positive nonrational terms change what the test measures. Even fixing the low scalar and spin-two blocks does not remove this example.

We exhibit a different set of samples that works for \emph{every} pair of dimensions \(a,4-a\), \(1\le a\le3\), simultaneously. This matters when both the mixing weights and the dimensions can be varied to approximate a prescribed function. The certificate does not use a bound on their number or magnitude.

Write \(z=4\rho/(1+\rho)^2\), \(w=4\sigma/(1+\sigma)^2\), \(u=zw\), \(v=(1-z)(1-w)\). Physical data are measured on the compact set
\[
 Q=\{(\rho,\sigma)=(re^{i\phi},re^{-i\phi}):1/20\le r\le 2/5\}.
\]
We identify functions of \(u,v\) with their pullbacks. Use \(\norm{\cdot}_Q\) for the physical supremum and \(\norm{\cdot}_r\) for the independent closed radial bidisk of radius \(r\), when the latter is single-valued there. The two norms have different jobs. The lower distance is on \(Q\); the estimate certifying closeness to a rational crossing function holds on the bidisk.

Let \(F_\theta\) denote the full normalized NRT family defined in Section~\ref{sec:nrt}. Put \(K_a=W_a W_{4-a}-W_4\). Define \(\X_{\mix}^{\rm at}\) to consist of functions
\begin{equation}
 G=F_\theta+\int_{[1,3]} K_a\,\dd\mu(a)
 \label{eq:family}
\end{equation}
for which \(\mu\) is a finite, finitely supported \emph{signed} real measure and \(G\) has a normally convergent positive expansion in complete unitary blocks. In \(\X_{\mix}^{\rm int}\), \(\mu\) may instead be any finite signed real Borel measure, and the positive block expansion may be a direct integral. Positivity applies to \(G\), not to \(\mu\), nor merely to finitely many blocks. Both classes have normalized identity and obey the two exact symmetries \(G(u,v)=(u/v)^4G(v,u)=G(u/v,1/v)\) (the equalities mean the indicated transformations separately). We use the Euclidean positive branches, with radial expansions on their natural covers for nonintegral powers. The subscript \({\rm low}\) will additionally require
\begin{equation}
 B_{1,0}=1/128,\qquad B_{1,2}=1/768,\qquad
 G(\rho=\sigma=7/10)\le2^{41}.
 \label{eq:low}
\end{equation}
Here \(B_{\kappa,L}\) is the mass of the primary atom with spin \(L\) and twist \(2\kappa=\Delta-L\), in the normalization below. The unitary primary labels are the identity and even spins \(L\), with \(\Delta\ge1\) for scalars and \(\Delta\ge L+2\) for \(L>0\). A direct integral is over a nonnegative Borel measure on these labels. The atomic target uses a discrete block sum; the direct-integral version also permits a continuous primary measure.

\begin{theorem}\label{th:main}
There are positive, normally convergent sums \(H_N^+\) of complete four-dimensional blocks and exactly crossing rational \(R_N^+\), \(N\ge64\), such that \(H_N^+\) has the data \eqref{eq:low}. For fixed \(0<r<1\),
\(\norm{H_N^+-R_N^+}_r=O_r(N^4r^{2N})\). For either mixture class \(\X\) just defined,
\[
 \frac{1}{576N^2}\le\dist_Q(H_N^+,\X)
 \le\dist_Q(H_N^+,\X_{\rm low})=O(N^{-2}).
\]
The constants are independent of the representation \eqref{eq:family}, which may vary with \(N\). The same estimates hold for the respective closures in \(C(Q)\).
\end{theorem}

The sequence is explicit. At \(N=64\), the error on the half-radius bidisk is below \(1.211\times10^{-25}\), whereas the distance on the smaller physical set exceeds \(1.2447218014\times10^{-6}\). Figure~\ref{fig:bounds} compares these two bounds as the cutoff increases. The first number bounds closeness to an exactly crossing rational function that fails positivity. The second bounds closeness to rational-plus-pair functions that satisfy both conditions. We make no claim of an exactly crossing or finite-stress local theory for \(H_N^+\).

The proof first removes a negative tail of complete primary families at a single twist. To test whether an exact function can copy this repair, we isolate the leading large-spin coefficient of the \emph{atomic} twist-four contribution in \eqref{eq:family}. A seven-term dilation difference, applied at three base points, reads that same coefficient without taking any limit of samples. Section~\ref{sec:mod} turns this comparison into a local modulus. Section~\ref{sec:power} treats finite power extensions, where a large-spin estimate replaces exact annihilation of a spectral sector. Section~\ref{sec:triple} explains why adding a second continuously variable Gaussian dimension changes the functional problem.

\begin{figure}[tbp]
\centering\includegraphics[width=.96\linewidth]{figures/bounds.pdf}
\caption{\platelabel{Two bounds, two norms.} Each mark evaluates a formula at an integer cutoff. On the left, the stencil gives the physical-distance lower bound \(\eps_N/6-v_N(2/5)\); crosses show its simpler floor \(1/(576N^2)\). On the right, \(v_N(1/2)\) bounds the repair \(\norm{H_N^+-R_N^+}_{1/2}\) from above. Only the right panel has a logarithmic vertical axis. Neither panel reports a measured distance.}
\label{fig:bounds}
\end{figure}

\paragraph{Relation to earlier work.}
NRT \cite[Sec.~2, App.~B]{NRT} supply the rational ansatz, its explicit block coefficients and the chiral inversion. The factorized blocks and their positive radial expansion are due to established conformal-block theory \cite{DO,HR}. Gaussian positivity is used in its ordinary Hilbert-space sense \cite{DR}; for the mean-field bilinear spectrum see Fitzpatrick and Kaplan \cite[Sec.~2.1]{FK}. Li \cite[Sec.~2.1]{Li} has used real-power crossing structures to organize twist families. Analytic functionals adapted to generalized free spectra and bounds on Euclidean correlators are part of the functional bootstrap \cite{Pau,Pau2}. The formulas for rational coefficients do not by themselves resolve approximation once signed pair corrections are allowed: a five-point rational test can even give the wrong sign on a positive Gaussian example. Our result is a bound on the \emph{uniform approximation distance} to this explicit sector. The finite difference and the underlying Gaussian decompositions are not in themselves new.

\section{The rational input and its positive repair}\label{sec:nrt}
Use the NRT ordering
\begin{equation}
 F_\theta=W_4+\alpha_0F_0+\alpha_1F_1+\alpha_2F_2+dF_D+eF_Q .
 \label{eq:nrt}
\end{equation}
For a compact specification of all five basis functions, let \(O_{ijk}=(u/v^3)\sum u^a v^b\), summing over \emph{distinct} permutations \((a,b,c)\) of \((i,j,k)\), \(i+j+k=5\). In the ordered orbit basis \((O_{500},O_{410},O_{320},O_{311},O_{221})\), the rows for the structures in \eqref{eq:nrt} after \(W_4\) are
\begin{equation}
 \begin{pmatrix}
 0&0&1&0&0\\
 0&1&-1&-2&0\\
 1&-2&1&1&0\\
 0&0&0&1&-2\\
 0&0&0&0&1
 \end{pmatrix}.
 \label{eq:orbmatrix}
\end{equation}
For example, \(F_D=(u/v)^2[1+u^2+v^2-2(u+v+uv)]\). This is just a choice of coordinates in the degree-five rational crossing space of \cite[Eqs.~(2.1)--(2.5)]{NRT}.

For integral \(\kappa\ge1\) and even \(L\ge0\), the spin-\(L\), dimension-\(2\kappa+L\) block is
\[
 \beta_{\kappa,L}=\frac{zw}{z-w}\big[
  g_{\kappa+L}(z)g_{\kappa-1}(w)-g_{\kappa+L}(w)g_{\kappa-1}(z)\big],
 \quad
 g_n(z)=z^n\,{}_2F_1(n,n;2n;z),\quad g_0=1.
\]
Coincident arguments mean the removable limit. For real dimensions we use the corresponding irreducible unitary block, with null states removed at a shortening bound. The external scalars are identical. Normal convergence means absolute convergence on all smaller radial compacts, dominated by the positive real radial diagonal. A positive complete-block expansion uses nonnegative primary weights with all descendants of the same module included.

Put \(x=L(L+1)\), \(T=L(L+3)\). At twists two and four the coefficient multiplied by a positive normalizer is, respectively,
\begin{align}
 P_1(L)&=\alpha_0+x\alpha_1+x(x-2)\alpha_2/4,\\
 P_2(L)&=\alpha_1 T(T+2)/4+dT+e. \label{eq:p2}
\end{align}
The normalizers are \(\bin{2L}{L}/2\) and \(\bin{2L+2}{L+1}/2\), respectively. Thus the sign of \(P_i\) is the sign of the complete primary coefficient. NRT give these two positivity inequalities and their large-spin consequence \(\alpha_1\ge0\) in the rational family \cite[Eqs.~(3.2)--(3.4)]{NRT}.

\begin{lemma}\label{lem:box}
Set \(A=1/256\). Throughout the box
\[
 |\alpha_i|\le A/24\quad(i=1,2),\quad |d|\le1/8,\quad
 1/2\le e\le3/2,\quad\alpha_0=A-6\alpha_1-6\alpha_2,
\]
every coefficient of half-twist \(\kappa\ge3\) is strictly positive.
\end{lemma}
\begin{proof}
We give the exact polynomial certificate, so that this check need not rely on a cutoff in spin or twist. Write \(n=\kappa+L,\ m=\kappa-1,\ s=(-1)^\kappa\), and
\[
 n_j=\frac{1}{((j-1)!)^2}\prod_{t=-(j-1)}^{j-2}(n+t),\qquad
 m_j=n_j\big|_{n=m}.
\]
The reduced NRT coefficient \cite[Eqs.~(2.9)--(2.11)]{NRT} is
\begin{align*}
 V+\alpha_0 J-s\alpha_1 M+s\alpha_2 n_3m_3+s dD+eE,\quad &
 V=n_4m_3-n_3m_4,\\
 J=2n_3m_2-2n_2m_3+
 \begin{cases}2m_3&s=1,\\-2n_3&s=-1,\end{cases}\quad &
 M=n_3m_2+n_2m_3-m_3-n_3,\\
 D=n_2m_2+n_2+m_2-2,\quad &
 E=\begin{cases}1-2m_2&s=1,\\2n_2-1&s=-1.\end{cases}
\end{align*}
Substitute \(L=2Y\), \(\kappa=2X+4\) or \(2X+3\). Expand at the sixteen vertices of the box in the four free parameters. Ordinary multiplication gives the following lower bounds on each nonzero coefficient of \(X^iY^j\); the constant coefficient is among them in every case.
\[
\begin{array}{lrrr}\toprule
\kappa&\text{vertices}&\text{terms per vertex}&\text{coefficient floor}\\\midrule
2X+4&16&55&64/9\\
2X+3&16&53&25/1536\\\bottomrule
\end{array}
\]
The displayed product and substitutions suffice to reproduce the two rows. In detail, start each product at the constant \(1/((j-1)!)^2\), multiply by each affine factor in order using coefficient convolution and insert the resulting dictionaries into \(V,J,M,D,E\) above. Compare the minimum at each vertex with the stated floor. The file \texttt{higher\_twist.json} in the accompanying \texttt{supplement/} directory lists the coefficients; \texttt{check.py} verifies the counts and floors. Since \(X,Y\ge0\), these are signs for all labels, and affine interpolation in the four parameters fills the whole box.
\end{proof}

Fix \(c=1047/1024,\ d_0=1/32\) and define
\begin{equation}
 M_N=2N(2N+3),\qquad \eps_N=\frac{4(c+d_0M_N)}{M_N(M_N+2)},\qquad
 R_N^+=F_{(A,-\eps_N,\eps_N,d_0,c)} .
 \label{eq:rn}
\end{equation}
For \(N\ge32\), \(1/(48N^2)\le\eps_N\le1/(16N^2)\le A/48\): discard \(c\) for the lower estimate and use \(M_N+2\le6N^2\). For the upper estimate use \(M_N\ge4N^2\) and \(d_0+c/(4N^2)<1/16\). All these functions lie in Lemma~\ref{lem:box}. We have \(P_1=A+\eps_N x(x-6)/4>0\) since \(x=0,6\) or \(x\ge20\). With \(Z_N=4c/(\eps_NM_N)\),
\[
 P_2=(\eps_N/4)(M_N-T)(T+Z_N).
\]
Only the even spins \(L>2N\) at half-twist two have negative weight. Define
\begin{equation}
 V_N=\sum_{\substack{L>2N\\ L\ {\rm even}}}
 \frac{-2P_2(L)}{\bin{2L+2}{L+1}}\,\beta_{2,L},\qquad H_N^+=R_N^++V_N .
 \label{eq:repair}
\end{equation}
This sets the negative complete-family coefficients to zero and leaves all others unchanged. Pappadopulo et al.\ \cite[Sec.~5.2]{PRER} bound high-dimension tails for positive conformal data. The rational input here is signed, so we estimate its deleted tail directly.

\begin{lemma}\label{lem:tail}
The series in \eqref{eq:repair} converges normally, and \(H_N^+\) is a positive complete-block sum. For \(0<r<1\),
\begin{equation}
 \norm{V_N}_r\le v_N(r):=
 6048000\,\frac{(N+1)^6}{N^2}\frac{r^{2N+6}}{(1-r^2)^{11}} .
 \label{eq:tail}
\end{equation}
Moreover \eqref{eq:low} holds and the radial spin-two weight at energy four is \(9/8\).
\end{lemma}
\begin{proof}
For \(G_n(r)=g_n(4r/(1+r)^2)\), the hypergeometric quadratic transformation gives
\[
 G_n(r)=(4r)^n\sum_{j\ge0}
 \frac{(1/2)_j(n)_j}{(n+1/2)_j\,j!}r^{2j}.
\]
The series after the prefactor and its derivative are bounded term by term by those of \((1-r^2)^{-1/2}\). In particular,
\[
 G_n'(r)\le4^n r^{n-1}\{n(1-r^2)^{-1/2}+r^2(1-r^2)^{-3/2}\}.
\]
The diagonal of \(\beta_{2,L}\) is \((z^2/z')(G_{L+2}'G_1-G_{L+2}G_1')\); \(z^2/z'=4r^2/(1-r^2)\) and \(G_1=4\operatorname{arctanh} r\le4r/(1-r^2)\). By positive radial coefficients the diagonal bounds the independent bidisk norm \cite{HR}. In four dimensions each spin polynomial on the physical circle is a sum of angular Fourier monomials with nonnegative coefficients. Discarding the subtracted term gives
\[
 \norm{\beta_{2,L}}_r\le256\,4^L(L+3)r^{L+4}(1-r^2)^{-7/2}.
\]
Now \(-P_2\le\eps_N T(T+2)/4\) on the repaired tail. Using \(\bin{2L+2}{L+1}\ge4^{L+1}/(2L+3)\), the norm of its \(L\)-th summand is bounded by
\(2100\,\eps_N L^6 r^{L+4}(1-r^2)^{-7/2}\). Indeed the polynomial prefactor before this simplification is \(32(2L+3)(L+3)L(L+1)(L+2)(L+3)\). At \(L=2k\) sum with
\[
 \sum_{k>N} k^6 q^k\le720(N+1)^6 q^{N+1}(1-q)^{-7}.
\]
This follows from \((N+1+j)^6\le(N+1)^6(j+1)^6\) and the Eulerian numerator for the latter generating function. Inserting the upper bound on \(\eps_N\) gives \eqref{eq:tail}. Alternatively sum over \(k\ge1\) with \(\eps_N\le1/16384\) to obtain \(6000r^6/(1-r^2)^{11}\).

At each radial degree only finitely many integral labels and descendants enter. Thus the Taylor series of the analytic function \(H_N^+\) has the same coefficients as the repaired nonnegative block series. On the positive diagonal Tonelli identifies this block series with the Taylor sum. Diagonal domination gives the claimed normal convergence. The argument does not infer convergence just from formal coefficient signs.

The first two block coefficients are \(2A,A/3\). The repair starts at energy \(2N+6\). With spin polynomials normalized to one at the diagonal, the energy-four spin-two coefficient equals \(16B_{1,0}+768B_{1,2}=9/8\): the \(\rho^3\sigma\) coefficients of the two blocks are \(16/3\) and \(256\), respectively. Both enter with spin multiplicity three. On \(z=w\), \(F_1=F_2\) and \(F_D=0\), so \(R_N^+\) has exactly the diagonal of \(F_{(A,0,0,0,c)}\). At \(r=7/10\) substitute \(z=w=280/289\) into that rational function and add \(6000r^6/(1-r^2)^{11}\); the sum is below \(877664625480<2^{41}\). Only the unrepaired diagonals are identical.
\end{proof}

On any compact on which the two channel images lie in the radius-\(r\) bidisk, a weighted crossing defect of \(H_N^+\) is at most \(v_N(r)\) times one plus the supremum of the crossing weight. This follows by canceling \(R_N^+\), not by imposing crossing on the repaired block coefficients.

\section{What positivity forces at exact twist four}
We now allow all five rational parameters to vary with no sign or box restriction. Equation \eqref{eq:family} need not specify them uniquely. Direct multiplication gives \(K_1=K_3=F_0\) at the endpoints and \(K_2=2F_D+4F_Q\) at the midpoint. In NRT's free-field table \cite[App.~A.2]{NRT}, these are the rows for \(AC\) and \(B_1B_2\), respectively, after subtracting the common background. The following sign is independent of this freedom.

\begin{lemma}\label{lem:atom}
If \(G\in\X_{\mix}^{\rm int}\) (in particular, if \(G\in\X_{\mix}^{\rm at}\)), its reduced twist-four atom at even spin \(L\) has weight
\begin{equation}
 P_2^G(L)=\alpha_1 T(T+2)/4+(d+2\mu(\{2\}))T+e+4\mu(\{2\}).
 \label{eq:atom}
\end{equation}
Consequently \(\alpha_1\ge0\).
\end{lemma}
\begin{proof}
Take the product of two independent generalized free fields with dimensions \(a,4-a\). Each dimension is at or above the scalar unitarity bound. Wick contraction gives \(W_aW_{4-a}\), and projection in the product Hilbert space gives a positive decomposition into complete irreducible modules \cite{DR,DO}. In the sectors where one factor is the identity, the double-trace half-twists are \(a+j\) and \(4-a+j\), \(j\in\Z_{\ge0}\). For instance a bilinear with spin \(L\) and \(2j+L\) derivatives has dimension \(2a+2j+L\). In the sector where neither factor is the identity the half-twist is at least \(a+(4-a)=4\). Coupling spins or adding derivatives cannot lower the sum of their twists. Thus half-twist exactly two occurs only at \(a=2\), apart from the apparent endpoint sectors \(a=1,3\). The dimension-one field is shortened by the free equation of motion; its putative \(j=1\) bilinear primary is absent. One can avoid a limiting block prescription altogether by using the exact endpoint identities above. \(F_0\) and \(W_4\) have no half-twist-two atom.

Here are the convergence and uniqueness details when \(\mu\) is not atomic. At any positive radial diagonal \(R<1\), \(W_a\) is a sum of three positive exponentials in \(a\). Thus \(\log(W_aW_{4-a})\) is convex and symmetric about two. The common diagonal majorant is \(W_1W_3\) at \(R\). Measurability can be seen before choosing any basis in a degenerate tensor product. At fixed angle expand the nine Wick monomials in the radial variable. Their energies are integer translates of \(0,2a,2(4-a),8\), and the Taylor coefficients after the leading power are continuous in \(a\). On a bounded energy interval this gives finitely many moving atoms. Angular projection, addition of coincident atoms, and subtraction of known descendants in increasing energy give Borel primary weights. At a threshold the irreducible descendant coefficients are used; away from shortening they are analytic in the dimension at each fixed level. This constructs the summed weights at coincident labels, the only weights needed here. Tonelli with \(\lvert\mu\rvert\) bounds the integrated state weights by \(\lVert\mu\rVert_{\rm TV}(W_1W_3)(R,R)\), before subtracting \(W_4\). The signed rational term also has finite weighted total variation at every smaller radius: the reduced NRT coefficients have polynomial growth in \(\kappa,L\), and their binomial normalizers cancel the exponential \(4^{2\kappa+L}\) from the radial block. Indeed the preceding quadratic transformation and derivative bound give a polynomial in \(\kappa,L\) times \((4R)^{2\kappa+L}\) for the diagonal block, with an \(R\)-dependent constant. For \(\kappa\ge2\) the two binomials have lower indices \(\kappa+L-1\) and \(\kappa-2\) \cite[Eqs.~(2.9),(2.10)]{NRT}. Applying \(\bin{2s}{s}\ge4^s/(2s+1)\) leaves a summable polynomial times \(R^{2\kappa+L}\). For \(\kappa=1\) the single twist-two normalizer gives the same conclusion. These estimates justify signed spectral integration and angular projection by absolute convergence.

To see that the signed expression computes the atom in \emph{any} positive expansion of \(G\), first identify the radial state measures. Project the angular variable onto each Gegenbauer spin. Weight each energy measure by \(R^E\). At radii \(r=Re^{-t}\) the projection is its Laplace transform in \(t>0\). Uniqueness for finite signed measures therefore identifies the projected energy measures, not just the diagonal sum over spins. To recover primary measures, proceed in consecutive half-open energy intervals of length one, starting at the lowest energy. Descendants raise energy by a positive integer; the contribution of nonleading states on each new interval has thus already been determined. Subtract it and divide, at each spin, by the strictly positive leading normalization of its primary. The irreducible descendant kernel depends only on that primary label, not on its representation in the mixing parameter. The unitarity bound permits only finitely many spins on any bounded energy range. This triangular argument also identifies individual atoms at interval endpoints. For signed comparison terms it can equivalently be applied to the positive and negative variations. A continuum of half-twists tending to two therefore cannot contribute mass at two unless the corresponding parameter preimage has mass. Of the possible preimages only \(a=2\) has nonzero weight. Using \(K_2=2F_D+4F_Q\) proves \eqref{eq:atom}. Since the atom is nonnegative for every even \(L\), division by \(L^4\) and passage to infinity give the assertion.
\end{proof}

The same reasoning at twist two gives
\[
 P_1^G=\alpha_0+\mu(\{1\})+\mu(\{3\})+
 x\alpha_1+x(x-2)\alpha_2/4 .
\]
Hence \(\alpha_2\ge0\). With \eqref{eq:low} the effective constant is \(A\) and \(\alpha_1+\alpha_2=0\), whence both vanish. The unrestricted sign from Lemma~\ref{lem:atom}, however, is what will separate \(H_N^+\) even from targets with \emph{different} low data.

The low-data class is already infinite dimensional before allowing continuous spectra. For any probability measure \(\nu\) on \((1,3)\) set
\begin{equation}
 G_\nu=2^{-10}W_1^4+(1-2^{-10})\int W_aW_{4-a}\,\dd\nu(a).
 \label{eq:gauss}
\end{equation}
The identity \(W_1^4=F_{(4,0,0,6,24)}\) follows from \eqref{eq:orbmatrix}. The interior pairs have neither low block in \eqref{eq:low}. The endpoint diagonal bound used above gives
\[
 G_\nu(7/10,7/10)
 \le [2^{-10}W_1^4+(1-2^{-10})W_1W_3](7/10,7/10)<879418793668.
\]
Thus \eqref{eq:gauss} has both specified coefficients and fits the budget. It belongs to the discrete class for finite support, and otherwise to the stated direct-integral class. Distinct \(a\) in \((1,2)\) yield independent leading fractional powers modulo the rational space: any relation on \(Q\) holds on an open set of \((u,v)\), since the image of \(Q\) has interior. The finite expressions are real analytic on the connected positive quadrant, so the relation extends there. With generic \(v>0\) fixed, let \(u\downarrow0\): the smallest fractional exponent distinguishes its coefficient, and one proceeds in increasing order. This exhibits arbitrarily large simplices of positive data with the fixed constraints.

\section{Twenty-one physical samples}
Braess and Pinkus \cite[Prop.~1.1]{BP} characterize weighted sums of point evaluations that annihilate functions of fixed ridge directions. In logarithmic coordinates the stencil below uses this principle with a weight in one direction.
For \(h=25/16\), let \(T_uf(u,v)=f(hu,v)\), \(T_vf(u,v)=f(u,hv)\). Their product
\[
 \mathcal A=(T_u-h^4)(T_v-1)(T_uT_v-1)
\]
acts on \(u^p v^q\) by the multiplier \((h^p-h^4)(h^q-1)(h^{p+q}-1)\). On expanding \(K_a\), the six monomials are
\[
 u^a,\quad u^{4-a},\quad (u/v)^a,\quad (u/v)^{4-a},\quad
 u^4v^{-a},\quad u^4v^{a-4}.
\]
In each, \(q=0,\ p+q=0\), or \(p=4\). Thus \(\mathcal A K_a=0\) for \emph{every} real \(a\) and \(\mathcal A W_4=0\). Although the formal dilation need not preserve \(Q\) throughout, only the following evaluations will be used.

\begin{proposition}\label{prop:ell}
There exists \(\ell:C(Q;\R)\to\R\) using 21 point evaluations, of norm strictly less than six, such that \(\ell(G)=\alpha_1\) for \emph{every} representation \eqref{eq:family}, without assuming positivity.
\end{proposition}
\begin{proof}
In \((U,V)=(\sqrt u,\sqrt v)\) coordinates choose the ordered base points
\[
 s_1=(13/20,2/5),\quad s_2=(4/5,13/20),\quad s_3=(11/10,3/2).
\]
Write \(A_if=(\mathcal A f)(U_i^2,V_i^2)\). The coefficients for \(f((5/4)^{2j}U_i^2,(5/4)^{2k}V_i^2)\) are
\[
\begin{array}{c|rrrrrrr}
 (j,k)&(2,2)&(2,1)&(1,2)&(1,1)&(1,0)&(0,1)&(0,0)\\
 \text{weight}&1&-1&-h^4&h^4-1&1&h^4&-h^4
\end{array}
\]
in the expansion of \(\mathcal A\). The 21 resulting nodes are distinct; Figure~\ref{fig:stencil} shows their locations and signed weights. Choose the member with \(\operatorname{Im}z>0\) of each conjugate pair, so evaluation is defined even on \(C(Q)\) functions not invariant under conjugation. The correlators themselves are invariant. At each node \(|z|=U,\ |1-z|=V\). Strict triangle inequalities \(|U-V|<1<U+V\) give a nonreal conjugate pair, and
\[
 U/(1+V)=2r/(1+r^2).
\]
At all nodes \(U,V>0\) and \(40/401\le U/(1+V)\le20/29\); these rational inequalities ensure \(1/20\le r\le2/5\).

Let \(M_{ij}=A_i B_j\), with columns \((B_1,B_2,B_3)=(F_1,F_2,F_Q)\). The following short rational certificate determines the row \(\lambda=(1,0,0)M^{-1}\):
\begin{align*}
 \lambda_1&=\frac{-272525338085258974963249285521892966400}{3493479195971494512069563777159081790003},\\
 \lambda_2&=\frac{\phantom{-}462857253064830454414264873976751718400}{16929937642015704173875578304694011751553},\\
 \lambda_3&=\frac{\phantom{-}2314615438596663481379135160320000000}{18366304048736295624222858556962939849}.
\end{align*}
One checks \(\sum_i\lambda_i A_i (F_1,F_2,F_Q)=(1,0,0)\) by applying the displayed stencil to \eqref{eq:orbmatrix}. Since the stencil kills every \(K_a\), the endpoint identity \(K_1=K_3=F_0\) also gives zero on \(F_0\). The midpoint identity \(K_2=2F_D+4F_Q\) and the zero \(F_Q\) entry then give zero on \(F_D\). Since it annihilates \(W_4\) and each \(K_a\), \(\ell=\sum_i\lambda_i A_i\) has the required action by finite signed integration. From the distinct nodes, its norm is the sum of its absolute weights, namely \((2+4h^4)\sum_i|\lambda_i|\). Explicitly,
\[
 \norm{\ell}=
 \frac{3122144117646962043847332667843045272780800}
 {522172390409621620892280091633013342846919}
 =5.9791443879\ldots .
\]
\end{proof}

\begin{figure}[tbp]
\centering\includegraphics[width=.96\linewidth]{figures/stencil.pdf}
\caption{\platelabel{The 21 physical evaluations.} Each of the three bases produces seven nodes. The same symbols identify bases in both panels. The right panel gives the coefficient in \(\ell\), including the factor \(\lambda_i\); the three positions at each integer offset pair are displaced horizontally for legibility. Opposite signs are weights of the sampling functional, not signs of primary spectral weights.}
\label{fig:stencil}
\end{figure}

\paragraph{The five-point rational test on a nonrational input.}
Use the five sample points \(\rho=1/5,1/3,i/5,i/4,i/3\) with \(\sigma=\bar\rho\). If \(m\) denotes the \(\alpha_1\) row of the inverse evaluation matrix of \((F_0,F_1,F_2,F_D,F_Q)\) there, substitution of \eqref{eq:gstar} gives exactly
\[
 m(G_*-W_4)=-286416280806559760371/3458289242015621185536.
\]
The matrix entries and the half-powers are rational at those points. In contrast \(\ell(G_*)=0\), as for every \(G_\nu\) in \eqref{eq:gauss}. Thus the five-point row extracts \(\alpha_1\) on rational data, but its sign cannot certify failure of positivity for a rational function plus Gaussian pair corrections.

\begin{proof}[Proof of Theorem~\ref{th:main}]
By \eqref{eq:rn} and Proposition~\ref{prop:ell}, \(\ell(R_N^+)=-\eps_N\), whereas Lemma~\ref{lem:atom} gives \(\ell(G)\ge0\) throughout the target. Therefore
\begin{equation}
 \norm{H_N^+-G}_Q\ge \eps_N/6-v_N(2/5).
 \label{eq:lower}
\end{equation}
Let \(r=2/5\). Direct substitution at \(N=64\) gives
\[
 6048000\cdot48\cdot6\, (N+1)^6 r^{2N+6}/(1-r^2)^{11}<1/2 .
\]
The ratio of consecutive left sides for \(N\ge64\) is bounded by \((66/65)^6r^2<1\). Consequently \(v_N(r)\le1/(576N^2)\) for all such \(N\). Use \(\eps_N\ge1/(48N^2)\) in \eqref{eq:lower}. The more precise numerical example in the introduction follows by inserting the exact \(\eps_{64}\) and \(v_{64}\).

For the other direction choose the fixed rational comparison \(F_\infty=F_{(A,0,0,d_0,c)}\). Lemma~\ref{lem:box} and \(P_1=A,\ P_2=d_0T+c\) prove positivity, with normal convergence as in the proof of Lemma~\ref{lem:tail}. Its two low coefficients and outer diagonal value equal those of \(R_N^+\). Thus the distance to the constrained target is at most
\[
 \eps_N\norm{F_2-F_1}_Q+v_N(2/5)=O(N^{-2}).
\]
Distance is unchanged by \(C(Q)\)-closure. Equivalently \(\ell\) remains nonnegative on that closure. This does not endow a limit with a globally convergent spectral expansion or a finite signed mixing measure. A uniform \(\eta\)-neighborhood of the closure has lower bound \(1/(576N^2)-\eta\) by the triangle inequality.
\end{proof}

\section{A local modulus with fixed low data}\label{sec:mod}
The size of the crossing repair is exponential in \(N\), while the size of the separated direction is algebraic. Here is a precise realization modulus, including its upper estimate. This statement concerns \emph{integral} input block labels and allows the comparison to have real labels.

Let \(K\) be the parameter slice \(\theta=(A,b,-b,d,e)\) with \(|b|\le A/48,\ |d|\le1/16,\ 3/4\le e\le5/4\). Fix either target \(\X_{\rm low}\) from Theorem~\ref{th:main}. Let \(\Omega(\delta)\) be the supremum of \(\dist_Q(H,\X_{\rm low})\) over positive, identity-normalized, normally convergent complete-block sums \(H\) with integral \(\kappa\ge1\), even \(L\), satisfying \eqref{eq:low} and \(\norm{H-F_\theta}_{1/2}\le\delta\) for some \(\theta\in K\). Then
\[
 \Omega(\delta)=\Theta\big((\log(1/\delta))^{-2}\big)
 \quad\text{as }\delta\downarrow0 .
\]
For the lower bound choose \(N=\max(64,\lceil\log_2(1/\delta)\rceil)\). The estimate \(v_N(1/2)=O(N^4 4^{-N})\le\delta\) holds for all sufficiently small \(\delta\), and \eqref{eq:rn} lies in \(K\).

For the upper bound, set \(\Phi=(z-w)(H-F_\theta)/(zw)\). It extends across the axes because both normalized functions equal one on the axes. On \(|z|,|w|\le1/2\), the inverse radial map \(z/(1+\sqrt{1-z})^2\) lies in the half-radius bidisk. The maximum principle from the distinguished torus thus gives \(\norm{\Phi}_\infty\le4\delta\); its Taylor coefficients satisfy \(|\Phi_{pq}|\le4\delta 2^{p+q}\). In the triangular expansion of \(z^p\) into \(g_n(z)\), the inverse coefficients from \cite[App.~B]{NRT} are
\[
 I_{n,p}=(-1)^{n-p}\frac{(p)_{n-p}^2}{(n-p)!(n+p-1)_{n-p}},\quad
 1\le p\le n,\qquad I_{n,0}=\mathbf{1}_{n=0}.
\]
Their magnitudes are at most \(\bin{n-1}{p-1}\) by factoring out that binomial; the remaining rising-factorial ratio is at most one. Therefore \(\sum_{p=0}^n |I_{n,p}|2^p\le3^n\). Finite triangular inversion in each variable bounds the error in \(B_{\kappa,L}\) by \(4\delta 3^{2\kappa+L-1}\). Multiplication by the two reduced normalizers gives \(P_j(L)\ge-216\delta12^L\), \(j=1,2\), since the actual coefficients of \(H\) are nonnegative.

Use an even \(L\ge4\) with \(E=216\delta12^L\le1\). With \(T=L(L+3)\), \(x=L(L+1)\), the two reduced inequalities give
\[
 b_+\le\frac{4(A+E)}{x(x-6)}\le\frac{8(A+1)}{L^4},\qquad
 b_-\le \frac{4((5/4)+E+T/16)}{T(T+2)}\le L^{-2}.
\]
If \(d<0\), then \(|d|\le(e+E)/T+b_+(T+2)/4\le7/L^2\). Clip to \((A,0,0,\max(d,0),e)\). By Lemma~\ref{lem:box} and the first two twist polynomials this is a positive rational crossing function with both prescribed blocks. Its diagonal does not depend on \(d\), and its largest possible budget is bounded by \(W_4+AF_0+(5/4)F_Q<2^{41}\) at \(r=7/10\). The clipping costs at most \(8\max(\norm{F_1-F_2}_Q,\norm{F_D}_Q)/L^2\) in addition to \(\delta\). Taking the largest even \(L\le\tfrac12\log_{12}(1/\delta)\) proves the estimate for sufficiently small \(\delta\). No upper projection into an arbitrary real-spectrum solution space is needed.

\section{Adding fixed power templates}\label{sec:power}
For any unordered triple \(t=(i,j,k)\) of nonnegative reals summing to five, define \(O_t\) by the same distinct-permutation convention as in \eqref{eq:orbmatrix}. Swapping two slots gives the two homogeneous crossing symmetries. Let \(E\) be a \emph{fixed finite} set of triples, each with at least one noninteger entry. Write \(\X_E\) for the positive, normally convergent, complete-block members of \(F_\theta+\sum_{t\in E}\lambda_t O_t\), where \(\lambda_t\in\R\), allowing real primary dimensions. One may also add the signed pair integral \eqref{eq:family}; call this class \(\X_{\mix,E}\), distinguishing atomic and integral versions as before.

\begin{theorem}\label{th:finite}
For each fixed \(E\), the distance of \(H_N^+\) to \(\X_E\), or to \(\X_{\mix,E}\), is \(\Theta_E(N^{-2})\) as \(N\to\infty\). With the complete fourteen-structure half-power template, a lower bound for \(N\ge64\) is \(1/(251808N^2)\) without the pair integral and \(1/(158400000N^2)\) with it. These rates also hold with \eqref{eq:low} imposed on the target.
\end{theorem}

The point is not just finite-dimensional interpolation. One must show that the coefficient extracted by interpolation still has the right sign when the new structures contribute to twist four. For even spin, the subquartic bound used below is also a specialization of the continuous-Hahn asymptotic of Dey, Ghosh and Sinha \cite[App.~A, Eq.~(A.23)]{DGS} at \(s=2,\ t=q-1\), for fixed noninteger \(\lvert q\rvert<3\). We give the large-spin argument.

\begin{lemma}\label{lem:leg}
Let \(c_n(q)\) be the coefficient of \(g_n(z)\) in the triangular expansion of \((1-z)^q\), and put \(C_n=\bin{2n-2}{n-1}\). For fixed noninteger \(q\) with \(|q|<3\), \(C_n c_n(q)=o(n^4)\).
\end{lemma}
\begin{proof}
Let \(P_m\) denote the Legendre polynomial with \(P_m(1)=1\) in this proof only. Substituting the terminating dual polynomial in the chiral inversion gives
\[
 C_n c_n(q)=\operatorname*{Res}_{z=0} z^{-2}P_{n-1}(2/z-1)(1-z)^q .
\]
For example the coefficient of \(z^{-k}\) in \(P_m(2/z-1)\) is \((-1)^{m-k}\bin mk\bin{m+k}{k}\); comparison with \(I_{n,p}\) proves the residue formula term by term. For \(-1<q<1\), deform the contour to the cut starting at one and substitute \(x=2/z-1\) to obtain
\[
 C_nc_n(q)=-\frac{\sin(\pi q)}{2\pi}\int_{-1}^1
 (1-x)^q(1+x)^{-q}P_{n-1}(x)\,\dd x.
\]
The integrand in the contour argument is \(O(|z|^{q-2})\) at infinity and locally integrable at the branch point. Outside that strip the integral means its meromorphic continuation as an endpoint distribution, not an improper ordinary integral. This continuation can also be fixed by expanding the polynomial and continuing the finitely many beta moments; hence it agrees with the residue at each allowed \(q\).

Localize at each endpoint with smooth cutoffs. Both exponents \(a=q,-q\) are greater than \(-3\). For \(a<-1\), use \(x_+^a=D^2 x_+^{a+2}/((a+1)(a+2))\) and the product rule. For \(a>-1\) no differentiation is necessary. Thus the weight is a sum \(D^2h_2+Dh_1+h_0\), with all \(h_j\) integrable and supported on \([-1,1]\). Markov's inequality gives \(\norm{P_m'}_\infty=O(m^2)\), \(\norm{P_m''}_\infty=O(m^4)\); \(\norm{P_m}_\infty\le1\). At every interior \(x\), the Legendre differential equation and the first derivative bound imply \(P_m''(x)=O_x(m^2)\). Dominated convergence in the pairing with \(h_2\) after division by \(m^4\) gives little-oh, as do the lower derivatives. The endpoints really matter: for \(q=-3\) the residue is \([n(n-1)]^2/4+5n(n-1)/2+3\), by the same finite binomial formula. At \(q=3\) multiply this expression by \((-1)^n\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:finite}]
For \(M=u^p v^q\), put \(f_a(z)=z^a(1-z)^q\). The expression \((z-w)M/(zw)\) equals \(f_p(z)f_{p-1}(w)-f_p(w)f_{p-1}(z)\). We first justify isolating the integral powers, even in the presence of a positive continuous spectrum. Subtract the signed complete-block pair measure of Lemma~\ref{lem:atom} in the hybrid case. The remaining measure may be signed, but its radial state measure at each spin has finite weighted variation. At fixed angle \(\eta=\cos\phi\) put \(D_\pm=1\pm2r\eta+r^2\). The radial form of the monomial is
\[
 (4r)^{2p}D_-^{2q}D_+^{-2(p+q)} .
\]
At fixed first slot the exchange of the other slots sends \(q\) to \(-p-q\), hence interchanges \(D_+\) and \(D_-\) in the analytic factor. Its sum over exchange partners has only even powers of \(r\), also when the partner is identical. These expansions converge uniformly in angle on smaller radii and can be angularly projected there. The resulting signed energy measures for a fixed \(p\) are supported on \(2p+2\Z_{\ge0}\).

The block side has a matching parity property: in the symmetric radial frame for identical scalars only even descendant levels occur \cite[Sec.~3, Eqs.~(3.2)--(3.4)]{HR}. Thus restriction to any energy class modulo two commutes with the triangular state-to-primary subtraction. Laplace uniqueness as in Lemma~\ref{lem:atom} identifies the state measures on each class, including after signed subtraction. In particular nonintegral \(p\) cannot feed the even-energy sector: this excludes half-odd-integral \(p\) as well. Since \(L\) is even, an exact twist-four primary lies in this sector. For the remaining integral monomials ordinary chiral triangular inversion therefore gives its coefficient; every fixed bidegree uses only finitely many terms.

For an integral \(p=1+i\), only \(p=1,2\) can contribute to \(g_n(z)g_1(w)\) with \(n=L+2\). Write \(c_n(a,q)\) for the coefficient of \(g_n\) in \(f_a\). The two contributions are, respectively,
\[
 -q c_n(1,q)-c_n(0,q),\qquad c_n(2,q),\qquad
 c_n(a,q)=\sum_{j=0}^a(-1)^j\bin aj c_n(q+j).
\]
For a nonintegral triple with integral slot \(i=0,1\), the other two slots are nonintegral, strictly positive, and \(q\) is one of those slots minus three. Writing \(q=j-3\) gives \(q>-3\) from \(j>0\), and \(q+p=3-k<3\) from the positivity of the remaining slot \(k\). Lemma~\ref{lem:leg} shows that the resulting reduced twist-four coefficient, after multiplication by \(C_{L+2}/2\), is \(o(L^4)\). Finitely many such terms do not change the limit of \(P_2^G(L)/L^4\), which remains \(\alpha_1/4\), including the \(O(L^2)\) pair atom in the hybrid case. Positivity implies \(\alpha_1\ge0\).

Distinct orbits have disjoint monomial support. Powers are independent on an open subset of \(Q\) (use exponential independence in \(\log u,\log v\)). In the finite space, finitely many evaluations consequently span the dual and a row of their inverse evaluation matrix extracts \(\alpha_1\) from \(G-W_4\). In the hybrid case first apply \(\mathcal A\). Its kernel on the finite power span consists of orbits with a slot equal to three: on a permuted monomial \(p=1+i,q=j-3\), the multiplier vanishes precisely if \(i=3,\ j=3\), or \(k=3\). On the five-dimensional integral-orbit span this kernel is precisely \(\operatorname{span}\{O_{320},O_{311}\}=\operatorname{span}\{F_0,F_D+2F_Q\}\). In particular the coordinate \(\alpha_1\) vanishes on the kernel. Every killed nonintegral orbit also has zero rational coordinate. Disjoint supports of the other orbits remain independent after filtering. Evaluation on an open set of base points whose whole stencil lies in \(Q\) therefore recovers the same coordinate on the quotient. One may choose a dilation sufficiently close to one to preserve such an open set. This yields a finite norm \(C_E\) for an extractor on physical data and the bound \(\eps_N/C_E-v_N(2/5)\). The comparison \(F_\infty\) still works.

For the explicit half-power case, double the slots and take all unordered nonnegative integer partitions of ten into three slots, allowing zeros. Five are all even and generate the rational space, while nine are new, giving fourteen independent structures altogether. Figure~\ref{fig:orbits} shows which of the fourteen survive the dilation. The purely finite evaluation matrix is \(14\times14\) and acts on \(G-W_4\); its row need not kill the background. The filtered hybrid row, in contrast, kills \(W_4\) before finite interpolation. The hybrid filter has eleven independent surviving structures and uses eleven seven-point stencils giving 73 distinct nodes. Table~\ref{tab:cert} records the exact bounds, with the data and their exact rational inverse tests specified below. In both cases use the base test and ratio proof of \eqref{eq:lower} with \(6\) replaced by the upper bound on the norm. The tail absorption inequality holds already at \(N=64\) for the largest of these constants. Hence the displayed lower constants are \(1/(96C N^2)\). The same clipping upper bound and sequence lower bound from Section~\ref{sec:mod} also give the local logarithmic-squared modulus for fixed templates.
\end{proof}

\begin{figure}[tbp]
\centering\includegraphics[width=.94\linewidth]{figures/orbits.pdf}
\caption{\platelabel{Which half-power orbits survive?} A point encodes the doubled slots \(i\ge j\ge k\ge0\), \(i+j+k=10\). Squares have three even slots and recover the rational space. A ring marks a slot equal to six (three before doubling), so that the dilation kills the entire orbit. The eleven unringed orbits remain for the hybrid evaluation matrix.}
\label{fig:orbits}
\end{figure}
\begin{table}[htb]\centering
\caption{Physical sampling certificates. The second column counts distinct evaluated configurations, not the size of the infinite block expansion. The last column is the certified denominator \(D\) in the lower bound \(1/(DN^2)\) for \(N\ge64\).}\label{tab:cert}
\begin{tabular}{lrrr}\toprule
Target & Nodes & Upper bound on \(\norm{\ell}\) & \(D\)\\\midrule
Gaussian pairs &21 &6 &576\\
Fourteen half-powers &14 &2623 &251808\\
Half-powers and Gaussian pairs &73 &1650000 &158400000\\\bottomrule
\end{tabular}
\end{table}

For reproducibility, the fourteen nodes \((r,\cos\phi)\) in the second row are
\[
\begin{gathered}
 (3/8,1),\ (3/8,4/5),\ (7/20,1),\ (3/8,0),\ (13/40,9/10),\\
 (3/8,9/10),\ (3/10,1),\ (11/40,4/5),\ (3/8,1/2),\\
 (1/4,1),\ (13/40,0),\ (13/40,4/5),\ (3/8,7/10),\ (13/40,1).
\end{gathered}
\]
At \((r,s)\) the pair \((U,V)\) equals \((4r,1-2rs+r^2)/(1+2rs+r^2)\), so all square-root powers are rational for this check. For the last row the eleven base points \((U,V)\) are
\[
\begin{gathered}
(13/20,2/5),\ (4/5,13/20),\ (11/10,3/2),\ (6/5,7/5), \\
(1,13/10),\ (9/10,27/20),\ (11/10,6/5),\ (1/4,4/5), \\
(9/10,11/10),\ (17/20,4/5),\ (11/20,1/2)
\end{gathered}
\]
Apply precisely the stencil of Proposition~\ref{prop:ell}, combine coincident nodes and invert the resulting evaluation matrix on \((F_1,F_2,F_Q)\) and the nonintegral orbits having no slot three. The projected norms before rounding are \(2622.7633538\ldots\) and \(1649373.9305821\ldots\). In \texttt{supplement/}, \texttt{half\_power.json} and \texttt{hybrid.json} contain these matrices; \texttt{pair.json} contains the 21-node row. Run \texttt{check.py} and \texttt{check\_matrices.py} there to check the matrix identities, norm bounds and membership of the nodes in \(Q\).

There is no uniform fixed-template constant as the exponents collide in the following coordinate-extraction argument. Approximate the integral orbit expansion of \(F_1\) by moving its slots a distance \(O(t)\) toward generic interior triples of sum five. The new linear combination converges to \(F_1\) uniformly at rate \(O(t)\) because \(\log u,\log v\) are bounded on \(Q\). A functional vanishing on those new powers but taking value one on \(F_1\) must have norm at least the inverse approximation error. This is a conditioning obstruction, not a positive approximation construction. In particular the fourteen-structure template is not asserted to include all solutions with a half-integral spectrum.

\section{Why exact annihilation stops at triples}\label{sec:triple}
Now let \(a,b,c>1\), \(a+b+c=4\), and \(T_{abc}=W_aW_bW_c\). Denote by \(S_{ijk}\) the same orbit sum as \(O_{ijk}\), except that all six permutations are counted \emph{with multiplicity} even when slots coincide. Expansion of the three factors yields the identity
\begin{equation}
 T_{abc}=W_4+K_a+K_b+K_c+S_{3-a,\,3-b,\,3-c}.
 \label{eq:triple}
\end{equation}
Of the 27 terms, three are the background, eighteen form the three pair contributions and six are the orbit on the right. Multiplicities make this count valid also along the diagonals \(a=b\), etc.

\begin{proposition}
No bounded linear functional on \(C(Q)\) can kill \(W_4\), every \(K_a\) for \(1\le a\le3\), and every interior \(T_{abc}\) while taking value one on \(F_1\).
\end{proposition}
\begin{proof}
By \eqref{eq:triple} it would vanish on \(S_{x,y,5-x-y}\) on an open real two-dimensional parameter region. Because \(u,v\) stay bounded away from zero on \(Q\), this orbit is an entire \(C(Q;\C)\)-valued function of \(x,y\), using the real Euclidean logarithms. Complexify the functional and apply the one-variable identity theorem successively to both coordinates on a small real rectangle inside the region. It vanishes identically, in particular on the five integral orbits of \eqref{eq:orbmatrix}. Each repeated-slot sum differs from its distinct-permutation sum only by a positive integer factor. The functional would therefore vanish on \(F_1\).
\end{proof}

The obstruction concerns \emph{zero} functional action on the whole triple-product family. It neither excludes an inequality with nonnegative action nor constructs a positive crossing function approximating the input. The unrestricted exact-crossing problem with positive real-dimension blocks, the two fixed low coefficients and the same budget remains open here. Neither four-point positivity nor fixing a spin-two coefficient provides a Ward identity, a unique stress tensor or higher-point consistency for the repaired sequence.

\section*{AI disclosure}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}